\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,booktabs}
\usepackage{tikz,placeins}
\usetikzlibrary{arrows.meta,calc,decorations.pathreplacing}
\definecolor{ink}{HTML}{173C56}
\definecolor{sea}{HTML}{007A76}
\definecolor{ochre}{HTML}{AE4B15}
\definecolor{mist}{HTML}{E1EFF6}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
 pdftitle={A lower bound for (p,2) and a tight (p,q)-theorem for axis-parallel rectangles}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\HD}{\operatorname{HD}}
\newcommand{\F}{\mathcal F}

\newcommand{\HH}{\mathcal H}
\newcommand{\VV}{\mathcal V}
\newcommand{\tile}[6]{%
 \filldraw[draw=ink,line width=.8pt,fill=#6] (#1,#2) rectangle (#3,#4);
 \node[font=\large,text=ink] at ({(#1+#3)/2},{(#2+#4)/2}) {\(#5\)};}
\tikzset{guide/.style={ink!67,densely dashed,thin},
  horizontal/.style={draw=sea,fill=sea!14,line width=.85pt},
  vertical/.style={draw=ochre,fill=ochre!15,line width=.85pt},
  dot/.style={circle,fill=ink,inner sep=1.6pt},
  note/.style={font=\small,text=ink},>={Stealth[length=4.5pt]}}
\title{A lower bound for \texorpdfstring{\((p,2)\)}{(p,2)} and a tight
\texorpdfstring{\((p,q)\)}{(p,q)}-theorem\\for axis-parallel rectangles}
\author{Chaya Keller\thanks{%
  Institute for the Theory of Computing,
  Faculty of Computer and Information Science,
  Ben-Gurion University of the Negev, Be'er Sheva 84105, Israel.\\
  School of Computer Science, Ariel University, Israel.\\
  \href{mailto:chayak@bgu.ac.il}{\texttt{chayak@bgu.ac.il}}.%
}}
\hypersetup{pdfauthor={Chaya Keller}}
\date{}
\begin{document}
\maketitle
\vspace{-3em}

\begin{abstract}
Let \(\HD_{\rm rect}(p,q)\) be the Hadwiger--Debrunner number for
axis-parallel rectangles in the plane. We give a geometric construction
showing that
\(\HD_{\rm rect}(p,2)\ge (9/2-o(1))p\), improving the previous
lower bound of \((5/2-o(1))p\). We also show the exact value
\(\HD_{\rm rect}(p,q)=p-q+1\) for all but finitely many values of $q$.
\end{abstract}

\section{Introduction}

\subsection{The \texorpdfstring{\((p,q)\)}{(p,q)} problem for axis-parallel rectangles}

Helly's theorem~\cite{Helly} gives a local condition under which a finite
family of convex sets in \(\mathbb R^d\) can be pierced by a single point.
In a family of at least \(d+1\) sets, a common point in every \(d+1\)
members guarantees one for the whole family. Hadwiger and
Debrunner~\cite{HD57} asked how many points suffice under a weaker
condition. For integers \(p\ge q\ge2\), a family of nonempty sets has
the \emph{\((p,q)\) property} if it has at least \(p\) members and
every \(p\) members include \(q\) with a common point. A set of points
\emph{pierces} the family if it meets every member.

For compact convex sets in \(\mathbb R^d\), Hadwiger and Debrunner
proved that \(p-q+1\) points suffice when \(q>\frac{d-1}{d}p+1\).
They conjectured that for every \(p\ge q\ge d+1\), the \((p,q)\)
property guarantees a piercing set whose size depends only on
\(p,q,d\). Alon and Kleitman~\cite{AK} proved this conjecture in 1992.
The least size that can be guaranteed is the Hadwiger--Debrunner number.

Here we consider finite families of closed axis-parallel rectangles in
the plane and write \(\HD_{\rm rect}(p,q)\) for the corresponding
number. The lower bound \(p-q+1\) holds for every \(p\ge q\ge2\).
Indeed, take \(q\) rectangles through one point and place \(p-q\)
pairwise disjoint rectangles away from them. We call the \((p,q)\)-theorem \emph{tight} when this bound is attained.

Hadwiger and Debrunner~\cite{HD60,HD64} proved that
\(\HD_{\rm rect}(p,q)\le \binom{p-q+2}{2}\) for all \(p\ge q\ge2\).
They obtained the exact value \(p-q+1\) when \(q\ge p/2+1\).
Dol'nikov~\cite{Dol} obtained the exact value whenever
\(p<\binom{q+1}{2}\), bringing the sufficient threshold for \(q\)
down to order \(\sqrt p\). Scheller~\cite{Scheller} used improved
\((p,2)\) bounds to study the range of equality for \(q\le12\)
(see the survey of Eckhoff~\cite{Eckhoff}).
Keller and Smorodinsky~\cite{KS} gave a general way to derive a tight
\((p,q)\)-theorem from a \((p,2)\)-theorem for families with Helly
number two. Rectangles have this property since pairwise intersecting
rectangles have a common point. For rectangles, Keller and Smorodinsky proved
that \(\HD_{\rm rect}(p,q)=p-q+1\) whenever \(q\ge7\log_2 p\).

For \(q=2\), a family with at least \(p\) members has the \((p,2)\)
property exactly when it contains no \(p\) pairwise disjoint rectangles.
We call a pairwise disjoint subfamily a \emph{packing} and write
\(a(\F)\) for the size of a largest packing in \(\F\).
The original quadratic upper bound was improved to \(O(p\log p)\) by
Wegner~\cite{Wegner68} and independently by K\'arolyi~\cite{Karolyi}.
The recurrence of Fon-Der-Flaass and Kostochka~\cite{FK} gives the
explicit bound \(p\lceil\log_2 p\rceil-2^{\lceil\log_2 p\rceil}+1\).
Correa, Feuilloley, P\'erez-Lantero and Soto~\cite{CFPS} improved the
asymptotic bound to \(O(p(\log\log p)^2)\), and Rao, Eom and
Kim~\cite{REK} subsequently obtained
\(O(p\log\log p\,\log\log\log p)\).

In 1985, Gy\'arf\'as and Lehel~\cite[Problem~4.3]{GL} asked whether
a linear bound holds. In a recent preprint, Zerbib~\cite{Zerbib}
answered their question affirmatively, proving
\[
       \HD_{\rm rect}(p,2)\le C(p-1)
       \quad\text{with } C<1.6\cdot10^{11}.
\]

\subsection{Lower bounds for \texorpdfstring{\((p,2)\)}{(p,2)}}

Wegner conjectured in 1965 that
\(\HD_{\rm rect}(p,2)\le 2p-3\)~\cite{Wegner,CD}.
His example for \(p=4\) requires five points, giving
\(\HD_{\rm rect}(4,2)=5\) by the recurrence of Fon-Der-Flaass and Kostochka~\cite{FK,Wegner68,CD}.
An example of Jel\'inek reproduced in~\cite{CFPS,CD} yields
\(\HD_{\rm rect}(p,2)\ge2p-6\) for \(p\ge5\).
Chen and Dumitrescu~\cite{CD} showed that \(\HD_{\rm rect}(5,2)\ge7\).

Ajwani, Gajjala, Raman and Ray~\cite{AGRR} disproved Wegner's
conjecture. Their revised preprint gives 64 rectangles with the
\((17,2)\) property that require at least 32 points, exceeding the
conjectured bound of 31. Bal~\cite{Bal} also gave a counterexample
with these parameters. Both works yield
\[
                  \HD_{\rm rect}(p,2)\ge(5/2-o(1))p.
\]

\subsection{Our results}

Our first result improves the asymptotic lower bound for the
\((p,2)\) problem from \(5/2\) to \(9/2\).

\begin{theorem}\label{thm:lower}
As \(p\to\infty\),
\[
    \HD_{\rm rect}(p,2)\ge \left(\frac92-o(1)\right)p.
\]
\end{theorem}

We start with a tiling by \(9r\) rectangles in which at most
\(2r+1\) tiles are pairwise disjoint. We then adapt the iterative
grid construction of Bal~\cite{Bal} and Ajwani et al.~\cite{AGRR},
using different families in the rows and columns to control how
much weight a single point can pierce. 

We ask whether the lower bound in Theorem~\ref{thm:lower} is
asymptotically sharp, that is, whether
\(\HD_{\rm rect}(p,2)=(9/2+o(1))p\).
We discuss this question in Section~\ref{sec:discussion}.

\begin{theorem}\label{thm:sharp}
For all integers \(p\ge q\ge 15{,}956\),
\[
    \HD_{\rm rect}(p,q)=p-q+1.
\]
\end{theorem}

The proof has three ingredients. First, we follow Keller and
Smorodinsky~\cite{KS} in removing largest packings in succession.
Second, in Section~\ref{sec:sharp-transfer} we introduce a way to
pierce the removed rectangles in groups through common points.
For each group size, we use a different part of the sequence of
packings to bound how many rectangles are left. This gives a
sufficient threshold of \(C+O(\sqrt C)\) when
\(\HD_{\rm rect}(p,2)\le C(p-1)\).

The third ingredient is the linear \((p,2)\) bound.
Zerbib~\cite{Zerbib} proved such a bound with
\(C<1.6\cdot 10^{11}\). To obtain the numerical threshold in the
theorem, we use the improved coefficient \(C=15{,}468\) obtained by
Keller and Zerbib~\cite[Theorem~1]{KZ}.

\section{The lower bound for \texorpdfstring{\((p,2)\)}{(p,2)}}\label{sec:lower}

A \emph{packing} is a pairwise disjoint subfamily, and we write
\(a(\F)\) for the size of a largest packing in \(\F\).
A family \(\F\) of at least \(p\) rectangles has the \((p,2)\)
property exactly when \(a(\F)\le p-1\). Thus, to obtain a lower
bound on \(\HD_{\rm rect}(p,2)\), we seek families with small
packing number that require many points to pierce.

\subsection{A stack of nine-tile blocks}
We start with a planar construction of \(9r\) closed rectangles
with packing number \(2r+1\). It consists of \(r\) copies of a
single block of nine rectangles, placed one above the other as
shown in Figure~\ref{fig:block}. If piercing the family required
\(9r\) points, the ratio of the minimum piercing size to the packing
number would be \(9r/(2r+1)\), tending to the desired \(9/2\).
At the boundaries of the tiles, however, one point can pierce
several rectangles. In the following subsections we adapt the grid
construction of Bal~\cite{Bal} to handle these boundary contacts.
The aim is to preserve essentially the same ratio of total weight
to packing number while ensuring that each point pierces rectangles
of total weight at most one.
\begin{lemma}\label{lem:tiling}
For each \(r\ge1\), there is a tiling of \([0,4]\times[0,4r]\)
by \(9r\) closed rectangles with \(a(\F)=2r+1\).
\end{lemma}
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.965cm,y=.965cm]

\tile{0}{0}{1}{2}{A}{mist}
\tile{1}{0}{2}{1}{B}{mist}
\tile{2}{0}{3}{1}{C}{mist}
\tile{3}{0}{4}{4}{D}{mist}
\tile{1}{1}{3}{2}{E}{white}
\tile{0}{2}{1}{4}{F}{sea!17}
\tile{1}{2}{3}{3}{G}{white}
\tile{1}{3}{2}{4}{H}{ochre!20}
\tile{2}{3}{3}{4}{I}{ochre!20}
\foreach \i in {0,...,4}{
  \node[below,scale=.8] at (\i,-.02) {\i};
  \node[left,scale=.8] at (-.02,\i) {\i};
}

\begin{scope}[xshift=5.15cm,yshift=.49cm,x=.96cm,y=.96cm]
  \foreach \i/\nam in {0/F,1/H,2/I,3/D}{
    \filldraw[draw=ink,thick,fill=white] (\i,.5) rectangle ++(1,1);
    \node[text=ink] at (\i+.5,1) {\(\nam\)};
  }
  \foreach \i/\nam in {0/A,1/B,2/C,3/D}{
    \filldraw[draw=ink,thick,fill=mist] (\i,1.5) rectangle ++(1,1);
    \node[text=ink] at (\i+.5,2) {\(\nam\)};
  }
  \filldraw[draw=ochre,very thick,fill=ochre!20]
    (1,.5) rectangle (2,1.5);
  \node[text=ink] at (1.5,1) {\(H\)};
  \foreach \i in {0,1,2}{
    \draw[ochre,thick]
      (\i+.23,1.73) -- (\i+.77,2.27)
      (\i+.23,2.27) -- (\i+.77,1.73);
  }
  \draw[ochre,line width=1.5pt] (1,1.5) -- (2,1.5);
  \fill[ochre] (1,1.5) circle (1.5pt) (2,1.5) circle (1.5pt);
  \node[above,text=ink,font=\small] at (2,2.62)
    {Bottom of the next block};
  \node[below,text=ink,font=\small] at (2,.38)
    {Top of the current block};
\end{scope}

\begin{scope}[xshift=10.45cm,yshift=-.83cm,x=.46cm,y=.46cm]
  \foreach \block in {1,2,3}{
    \pgfmathtruncatemacro{\baseheight}{4*(\block-1)}
    \begin{scope}[shift={(0,\baseheight)}]
      \foreach \nam/\xl/\yb/\xr/\yt/\pick in {
        A/0/0/1/2/1, B/1/0/2/1/0, C/2/0/3/1/1,
        D/3/0/4/4/0, E/1/1/3/2/0, F/0/2/1/4/0,
        G/1/2/3/3/0, H/1/3/2/4/2, I/2/3/3/4/0}{
        \pgfmathtruncatemacro{\selected}
          {(\pick==1)||((\pick==2)&&(\block==3))}
        \ifnum\selected=1\relax
          \def\tilefill{sea!85!black}
          \def\tiletext{white}
        \else
          \def\tilefill{mist!65!white}
          \def\tiletext{ink}
        \fi
        \filldraw[draw=ink,fill=\tilefill]
          (\xl,\yb) rectangle (\xr,\yt);
        \node[font=\scriptsize,text=\tiletext]
          at ({(\xl+\xr)/2},{(\yb+\yt)/2}) {\(\nam_{\block}\)};
      }
      \draw[ink!45] (4,2) -- (4.4,2);
      \node[right,text=ink,font=\scriptsize] at (4.45,2.33)
        {Block \block};
      \node[right,text=sea!85!black,font=\scriptsize] at (4.45,1.55)
        {\(A_{\block},\,C_{\block}\ifnum\block=3\relax,\,H_3\fi\)};
    \end{scope}
  }
  \foreach \y in {0,4,8,12}{
    \draw[ink,thick] (-.12,\y) -- (4,\y);
    \node[left,text=ink,font=\scriptsize] at (-.12,\y) {\y};
  }
  \foreach \i in {0,...,4}{
    \node[below,text=ink,font=\scriptsize] at (\i,-.05) {\i};
  }
\end{scope}
\end{tikzpicture}
\caption{The basic block of nine rectangles is shown on the left.
In the middle panel, choosing \(H\) for the packing in one block
rules out \(A,B,C\) in the block immediately above it.
On the right, \(r=3\) copies of the basic block are placed one above
the other in the plane, with a packing of \(2r+1=7\) rectangles
highlighted in green.}
\label{fig:block}
\end{figure}

\begin{proof}
Translate the leftmost block in Figure~\ref{fig:block} vertically by
\(0,4,\ldots,4(r-1)\) and fix a packing. A block may contribute
three tiles, but then it restricts the choices in the adjacent blocks.
To count these restrictions, we mark the ends of each block.
Mark the \emph{bottom} of a block if the packing contains \(B\)
or \(C\), or contains both \(A\) and \(D\).
Mark the \emph{top} if it contains \(H\) or \(I\), or contains
both \(F\) and \(D\). For each block we claim that
\[
   \#\{\text{selected rectangles in the block}\}
   \le 1+\#\{\text{marked ends of the block}\}.
\]
If \(E\) is selected, only \(H\) or \(I\) can accompany it, and
choosing either marks the top. Similarly, \(G\) can only be joined
by \(B\) or \(C\). Suppose then that \(E,G\) are absent.
If \(D\) is absent as well, the packing selects at most one from
each of the pairs \(A,F\), \(B,C\), and \(H,I\). Each of the last
two pairs contributes only if its end is marked.
If \(D\) is present, it excludes \(C,I\). Of the remaining rectangles
at most one of \(A,B\) and at most one of \(F,H\) can be chosen.
Each choice marks the corresponding end, proving the claim.

At every interface at most one of the two incident ends can be marked.
Indeed, \(H\) below excludes \(A,B,C\) above, and \(I\) below excludes
\(B,C,D\) above. Together \(F,D\) below exclude all four. There are
\(r-1\) interfaces and two outer ends, so at most \(r+1\) ends are
marked. The packing has size at most \(2r+1\).
Taking \(A,C\) in each block and \(H\) in the top block attains equality.
\end{proof}

\subsection{Weights on interiors and boundaries}\label{sec:interiors}

Assign a nonnegative weight \(w_R\) to each rectangle. Write
\(W(\F)=\sum_{R\in\F}w_R\) and call \(\sum_{R\ni z}w_R\) the
\emph{load} at \(z\). A coordinate is \emph{regular} if it is not a
side coordinate of the family on the corresponding axis.
Consider three conditions on the load.
\begin{itemize}
\setlength{\itemsep}{1pt}
\item[(I)] The load is at most one when both coordinates are regular.
\item[(X)] The load is at most one when the first coordinate is regular.
\item[(C)] The load is at most one everywhere.
\end{itemize}
For rectangles of positive area, (I) is exactly the condition that the
weights of the interiors containing any point sum to at most one.
Indeed, we can move the point slightly to make both coordinates
regular while staying in all these interiors. In particular, the
tiles of our stack with unit weights satisfy (I).

A \emph{fractional piercing} assigns nonnegative weights to finitely
many points so that each rectangle contains weight at least one.
Under (C), any fractional piercing \(z\mapsto b_z\) has total mass at
least \(W(\F)\), since
\[
        \sum_z b_z\ \ge\ \sum_z b_z\sum_{R\ni z} w_R
        =\sum_R w_R\sum_{z\in R} b_z \ \ge\ W(\F).
\]
An ordinary piercing is the special case of unit point weights.

We will pass from (I) to (X), and from (X) to (C). Each time we
need to control the load on just one more set of lines. Under (I)
the load at a point with regular first coordinate is at most two.
Move the point slightly up and down to regular ordinates. Every
rectangle through it contains at least one of the two new points.
Likewise, under (X) the load everywhere is at most two, by moving
left and right. This factor of two explains why we will halve the
weights when we superimpose two families.

\subsection{Assigning rectangles to lines}

We will put thin horizontal and vertical copies of families on a grid.
To bound a packing by the number of grid cells, we need to assign the
members of a packing in any given row to distinct columns.
For the load estimates it is essential that the column lines avoid
all vertical sides of the row rectangles.

Call a line a \emph{marker}. We may assign a rectangle to a marker
if it meets the line. The assignment may depend on the packing.

\begin{lemma}\label{lem:mark}
If \(a(\F)\le a\) and \(a,m\) are positive integers, one can place \(m\) translated copies
of \(\F\) in disjoint horizontal strips and choose \((m+1)a\)
distinct regular vertical markers so that every packing of their union
can be matched to distinct markers. The analogous assertion holds with
the two directions exchanged.
\end{lemma}
\begin{proof}
First allow several labels at the same abscissa and allow them to
lie on the sides of rectangles. For a single copy let \(f(x)\) be the largest size of
a packing using
rectangles ending at or to the left of \(x\). Place \(f(x)-f(x^-)\)
labels at each jump. There are \(a(\F)\) labels.
Any packing can be matched to these labels.
Indeed, for any subcollection of the packing, take a connected component
\([u,v]\) of the union of its horizontal projections. The rectangles of
the subcollection projecting into this component can be added to a
packing of size \(f(u^-)\) ending strictly before \(u\).
There are thus at most \(f(v)-f(u^-)\) such rectangles, and this many
labels are available in \([u,v]\). Each label there is met by some
rectangle of the subcollection. Sum over the components and apply
Hall's theorem~\cite{Hall}.

The labels obtained in this way may be forced onto vertical sides.
A single extra marker per label will suffice to move them off the sides
in all \(m\) copies at once. Place the copies in disjoint horizontal
strips. Shift the \(i\)-th copy to the right by \(i\delta\) for
\(1\le i\le m\). For each old label at \(x\), place \(m+1\) markers
near \(x+(s+\tfrac12)\delta\), \(0\le s\le m\). Take
\((m+2)\delta\) smaller than the least positive gap between
vertical side coordinates, and perturb the markers by less than
\(\delta/10\) to make them distinct. All are regular. Figure~\ref{fig:markers}
illustrates the assignment for a single old label.

Match separately in each copy using the old labels. Each old label
receives at most one request per copy. A rectangle ending at the old
label in copy \(i\) can use the first \(i\) new markers, one starting
there can use the last \(m-i+1\), and one spanning it can use all.
Serve ending and spanning requests from the left in increasing copy
order, then starting requests from the right in decreasing copy order.
The request from copy \(i\) has rank at most \(i\) on the first
list or at most \(m-i+1\) on the second. The two lists use disjoint
markers since there are at most \(m\) requests.
If \(a(\F)<a\), add unused regular lines to reach the stated number.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.24cm,y=.68cm]
\foreach \j in {0,1,2,3}{
  \draw[guide] (\j+.5,0)--(\j+.5,3.95);
  \node[note,above] at (\j+.5,3.95) {\(L_{\j}\)};
}
\foreach \i in {1,2,3}{
 \draw[ink!60] (\i,0)--++(0,-.12) node[note,below] {\(x+\ifnum\i=1\relax\else\i\fi\delta\)};
}
\foreach \j/\a/\b/\d in {1/-1.28/1/.5,2/2/5.28/3.5,3/-1.28/3/1.5}{
  \pgfmathsetmacro{\y}{4.15-1.12*\j}
  \ifnum\j=2
   \draw[vertical,fill opacity=.75] (\a,\y-.36) rectangle (\b,\y+.36);
  \else
   \draw[horizontal,fill opacity=.8] (\a,\y-.36) rectangle (\b,\y+.36);
  \fi
  \node[note,anchor=east] at (-1.37,\y) {Copy \(\j\)};
  \node[dot] at (\d,\y) {};
  \draw[ink!80,thin] (\j,\y-.5)--(\j,\y+.5);
}
\draw[ink!55,thin] (-1.3,0)--(5.3,0);
\end{tikzpicture}
\caption{Three requests for a label originally at \(x\).
The endpoints in copies 1 and 3 are right endpoints, so we assign
\(L_0,L_1\) from the left. Copy 2 starts at its shifted label and
uses \(L_3\). The black dots give the matching.}
\label{fig:markers}
\end{figure}

\subsection{The grid construction}\label{sec:grid}

The following lemma explains the use of two different families.
The new ratio is nearly the average of the two old ones. As long as
the row family satisfies (X), we may keep using the original tiling
in the columns, even though it satisfies only (I).

\begin{lemma}\label{lem:grid}
Let \(a,b\) be positive integers and let \(\HH,\VV\) be weighted
families with \(a(\HH)\le a\) and \(a(\VV)\le b\).
Suppose \(\HH\) satisfies (X). For any integer
\(m\ge1\) there is a weighted family \(\mathcal G\) with
\begin{equation}\label{eq:gridweight}
 a(\mathcal G)\le K=(m+1)^2ab,\qquad
 \frac{W(\mathcal G)}{K}
 =\frac{m}{2(m+1)}
   \left(\frac{W(\HH)}a+\frac{W(\VV)}b\right).
\end{equation}
If \(\VV\) satisfies (I), then \(\mathcal G\) satisfies (X).
If \(\VV\) satisfies (X), then \(\mathcal G\) satisfies (C).
\end{lemma}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.05cm,y=1.06cm]
\begin{scope}
\foreach \x in {1,2,3,4}{
  \fill[ochre!10] (\x-.12,.25) rectangle (\x+.12,3.75);
  \draw[guide] (\x,.22)--(\x,3.77);
  \node[note,below] at (\x,.21) {\(\x\)};
}
\foreach \y in {1,2,3}{
  \fill[sea!10,fill opacity=.65] (.26,\y-.12) rectangle (4.73,\y+.12);
  \draw[guide] (.24,\y)--(4.76,\y);
  \node[note,left] at (.25,\y) {\(\y\)};
}
\draw[horizontal] (.52,2.015) rectangle (3.58,2.101);
\draw[vertical] (2.895,.47) rectangle (2.96,3.45);
\draw[sea,thin] (.52,2.015) rectangle (3.58,2.101);
\draw[ink,thick] (2.72,1.72) rectangle (3.28,2.28);
\node[note,text=sea,above] at (1.48,2.12) {\(R\)};
\node[note,text=ochre,right] at (3.05,1.46) {\(S\)};
\node[note] at (2.5,4.18) {Four columns and three rows};
\end{scope}
\draw[ink!50,thin] (3.28,2.28)--(6.55,3.75) (3.28,1.72)--(6.55,.25);
\begin{scope}[shift={(6.55,.25)}]
 \fill[white] (0,0) rectangle (3.5,3.5);
 \fill[sea!9] (0,1) rectangle (3.5,2.5);
 \fill[ochre!10] (1,0) rectangle (2.5,3.5);
 \draw[guide] (1.75,0)--(1.75,3.5) (0,1.75)--(3.5,1.75);
 \draw[horizontal] (0,1.844) rectangle (3.5,2.38);
 \draw[vertical] (1.094,0) rectangle (1.5,3.5);
 \fill[ink] (1.094,1.844) rectangle (1.5,2.38);
 \draw[ink!75,thin] (0,0) rectangle (3.5,3.5);
 \node[dot] at (1.75,1.75) {};
 \node[note,below right,inner sep=2pt] at (1.75,1.75) {\((3,2)\)};
 \node[note,text=sea] at (3.07,2.11) {\(R\)};
 \node[note,text=ochre] at (1.30,.49) {\(S\)};
 \node[note] at (1.75,3.93) {The cell \((3,2)\)};
\end{scope}
\end{tikzpicture}
\caption{A row rectangle \(R\) meets the third vertical marker and
a column rectangle \(S\) meets the second horizontal marker.
Both would be assigned to \((3,2)\). They intersect in the dark region
even though neither contains the grid point.}
\label{fig:grid}
\end{figure}

\begin{proof}
Think of \(\HH\) as the family for a row and of \(\VV\) as the family
for a column, before we interchange its two axes.
Apply Lemma~\ref{lem:mark} separately to \(\HH\) and \(\VV\), with
vertical markers for both. We obtain two families with \(k=(m+1)a\)
and \(\ell=(m+1)b\) markers, respectively. By strictly increasing piecewise
linear changes of the first coordinate send the markers to consecutive
integers starting at one. Compress each family in the second coordinate
into \((-\varepsilon,\varepsilon)\). Choose \(\varepsilon<1/3\)
smaller than the distance of every marker from every vertical side
in its own family, measured after the changes of first coordinate.
Within each strip the copies remain disjoint from one another, and
these changes preserve all coordinate equalities and inequalities
within each copy.

Place the first family along each of the \(\ell\) rows \(y=i\).
Interchange the axes of the second family and place it along each of
the \(k\) columns \(x=j\). Halve all weights. A row rectangle meets a column rectangle
exactly when each meets the other's marker. Indeed, on entering the
other strip a rectangle must span its full width, as neither of the
relevant sides can lie in the strip.
See Figure~\ref{fig:grid}. Now fix a packing in the whole grid.
In row \(i\) match its members to distinct vertical markers and
assign the rectangle matched to \(x=j\) to cell \((j,i)\).
Proceed in the same way in each column.
The assigned cells are distinct even between rows and columns, as
two rectangles assigned the same cell would intersect. Thus the packing
size is at most \(k\ell\). The total weight is
\(m(\ell W(\HH)+kW(\VV))/2\), proving~\eqref{eq:gridweight}.

What happens to the load? For the first assertion consider a point with regular first coordinate.
Its row contribution is at most \(1/2\). Its column contribution is at
most one by (I) and the two-sided displacement observation,
since the original second coordinate in a column is regular.
If it lies in a row strip, its second coordinate avoids every horizontal
side of the column rectangles. Hence both coordinates are regular for
the column, and the column contribution drops to at most \(1/2\).
This proves (X).

For the second assertion take any point. Each of its two contributions
is at most one by (X) and the two-sided displacement observation.
When both are present, the column strip avoids every vertical side of
the row rectangles and the row strip avoids every horizontal side of
the column rectangles. Thus each contribution is at most \(1/2\).
This proves (C).
\end{proof}

\subsection{Iteration}

\begin{proposition}\label{thm:transfer}
The supremum of \(W(\F)/a(\F)\) over nonempty weighted families is
the same under each of (I), (X), and (C).
\end{proposition}
\begin{proof}
Fix \(\F\) satisfying (I) and put \(s=W(\F)/a(\F)\). Use \(\F\) as
\(\VV\) in each step. Initially \(\HH\) consists of one rectangle of weight one.
At each step replace \(\HH\) by the grid of Lemma~\ref{lem:grid}.
It still satisfies (X). Divide its weight by the packing bound \(K\)
in~\eqref{eq:gridweight}, which we use as \(a\) in the next step.
For fixed \(m\), the ratios \(x_j\) so obtained satisfy
\[
              x_0=1,\qquad x_{j+1}=\frac{m}{2(m+1)}(x_j+s).
\]
Thus \(x_j\) converges to \(ms/(m+2)\). One last application with two copies
of the resulting family gives (C) with ratio at least
\(mx_j/(m+1)\). Let \(j\) and then \(m\) tend to infinity. The reverse inequalities follow from the definitions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lower}]
Give the tiles in Lemma~\ref{lem:tiling} unit weight. They satisfy (I)
with ratio \(9r/(2r+1)\). In particular, Proposition~\ref{thm:transfer}
gives ratios arbitrarily close to \(9/2\) under (C).

For an explicit error estimate take \(r=m=2^j\) and use \(j\)
steps followed by the final symmetric step. The resulting family
has packing size at most
\[
 P=(m+1)^2\big((m+1)^2(2m+1)\big)^{2j}
       \le 2^{6j^2+10j+2}
\]
and total weight at least \((9/2-O(2^{-j}))P\), since the recurrence
contracts by a factor less than \(1/2\) and its limit is
\[
   \frac{m}{m+2}\cdot\frac{9m}{2m+1}=\frac92-O(1/m).
\]
For large \(p\), take \(j=\lfloor\sqrt{\log_2(p-1)/8}\rfloor\).
Then \(P\le (p-1)^{7/8}\) for sufficiently large \(p\).
Use \(\lfloor(p-1)/P\rfloor\) separated copies. Their packing size
is at most \(p-1\), and their total weight is at least
\((9/2-O(2^{-j}))(p-1-P)\). Since \(2^{-j}=\exp(-\Omega(\sqrt{\log p}))\),
the required estimate follows. There are at least \(p\) rectangles for large \(p\), since each has weight at most one.
\end{proof}
The construction also gives a lower bound for fractional piercing.
Indeed, by condition (C), every fractional piercing has mass at
least the total weight of the rectangles. Thus, for some absolute
constant \(c>0\) and every sufficiently large \(p\), there is a
family with the \((p,2)\) property for which every fractional
piercing has mass at least
\[
   \frac92 p-O\bigl(p\exp(-c\sqrt{\log p})\bigr).
\]

Since pairwise intersecting rectangles have a common point, (C)
is also precisely the system of clique inequalities for the standard
linear programming relaxation of rectangle packing. Thus the same
examples give an integrality gap of at least \(9/2-o(1)\) for that
relaxation, with unit objective coefficients.

\FloatBarrier

\section{A tight \texorpdfstring{\((p,q)\)}{(p,q)}-theorem for large \texorpdfstring{\(q\)}{q}}\label{sec:sharp-transfer}

Suppose that every family \(\F\) of rectangles can be pierced by at
most \(C a(\F)\) points. How large must \(q\) be for the \((p,q)\)-theorem
to be tight? We first give a bound in terms of \(C\) and then apply
the estimate of Keller and Zerbib~\cite{KZ}.

\begin{proposition}\label{prop:tight}
Suppose \(C a(\F)\) points suffice to pierce every finite family
\(\F\) of rectangles. Let \(t\ge3\) and \(N\ge4t-7\) be integers such that
\begin{equation}\label{eq:conditions}
 N\le 2C-1,\qquad
 N(1-1/t)\ge C+4t-\frac{23}4-3H_t+\frac{11}{2t},
 \qquad H_t=\sum_{s=1}^t\frac1s.
\end{equation}
Then \(\HD_{\rm rect}(p,q)=p-q+1\) for all \(p\ge q\ge N+2\).
For large \(C\) one can take \(N=C+4\sqrt C+O(1)\).
\end{proposition}

Here is the idea. Remove \(N\) largest packings in succession.
If their union has \(D\) rectangles, we could pierce them one at
a time at a cost of \(D\) points. We want to save enough of these
points to pierce the remaining family. Suppose its largest packing
has size \(u\). The saving we aim for is \(Cu\). If all the
packings have size close to \(u\), this means that we have to
pierce almost all the removed rectangles in large groups. If the
first few packings are much larger, we can afford to pierce many of
their members individually. To handle both situations at once, we
count how many rectangles remain after we have pierced all the large
groups we can find.

\subsection{Counting the remaining rectangles}

The \emph{depth} of a family is the maximum number of its members
containing a point. For a rectangle \(R\), let \(X_R,Y_R\) be its
coordinate projections. We use the strict partial order
\begin{equation}\label{eq:order}
  R\prec S\quad\Longleftrightarrow\quad
  X_R\subset\operatorname{int}X_S
  \quad\text{and}\quad Y_S\subset\operatorname{int}Y_R .
\end{equation}
We say that comparable rectangles \emph{cross properly}.
A chain can be pierced by one point. We will also use this fact
in Section~\ref{sec:discussion}.

\begin{lemma}\label{lem:depth}
A family of depth less than \(s\), where \(s\ge2\), has at most
\(M_s a(\F)\) members, where \(M_s=(s-1)(4s-7)\).
\end{lemma}
\begin{proof}
We recall the coloring argument of Asplund and Gr\"unbaum~\cite{AG}.
By slightly enlarging the rectangles and perturbing the endpoints,
we can make all side coordinates on each axis distinct while preserving
the intersection graph. Since the depth is the clique number by the
Helly property, it is unchanged. Use the order~\eqref{eq:order} on
these rectangles. The lengths of the longest chains ending at each
rectangle partition the family into at most \(s-1\) antichains.

In an antichain, any two intersecting rectangles give at least two
incidences of a corner of one with the other. Indeed, if neither
projection contains the other on either axis, each rectangle contains
a corner of the other. If one projection contains the other, the two
endpoints of the shorter projection give two corners unless the
rectangles cross properly. Each corner lies in at most \(s-2\)
other rectangles. Hence the intersection graph on any \(n\) members
of the antichain has at most \(2(s-2)n\) edges. Repeatedly delete
a vertex of degree at most \(4(s-2)\) and color in reverse order.
We obtain at most \(4s-7\) color classes in each antichain, each a packing.
\end{proof}

\subsection{Piercing the removed packings}

\begin{proof}[Proof of Proposition~\ref{prop:tight}]
Let \(\F\) have the \((p,q)\) property. At any stage with parameters
\((r,b)\), every packing has size at most \(r-b+1\). Otherwise
\(r-b+2\) disjoint rectangles and any \(b-2\) others violate the
property. Removing a packing of size \(a\) leaves the \((r-a,b-1)\)
property, since at most one of the \(b\) rectangles with a common
point can come from the packing.

As \(q\ge N+2\), we may carry out all \(N\) removals. Denote the
successive maximum packings by \(\mathcal P_i\), their sizes by
\(a_i\), and set \(D=\sum_{i=1}^N a_i\). Let \(u\) be the size
of a largest packing in the family left over. This family has the
\((p-D,q-N)\) property, so
\begin{equation}\label{eq:budget}
 a_1\ge\cdots\ge a_N\ge u\ge1,\qquad
 D-N+u\le p-q+1 .
\end{equation}

If \(u=1\), one point pierces the remaining family.
Reinsert the packings in reverse order. When reinserting a packing
of size \(a\), take any current piercing point and assign each
rectangle through it to a packing member it meets. Such a member
exists by maximality at the time of removal. Each group together
with its packing member is pairwise intersecting, so it has a common
point. Replace the chosen point by one point per group, including one
for each unused packing member. This costs at most \(a-1\) additional
points, as required by~\eqref{eq:budget}.

Suppose \(u\ge2\). Work first with the union of the removed packings.
For \(s=t,t-1,\ldots,2\), repeatedly pierce and remove groups of
\(s\) rectangles through one point until none remain. Let \(n_s\)
be the number left at the end of step \(s\), and put \(n_{t+1}=D\).
Pierce the last \(n_2\) rectangles individually. The total cost is
\begin{equation}\label{eq:cost}
       n_2+\sum_{s=2}^t\frac{n_{s+1}-n_s}{s}
       =\frac Dt+\sum_{s=2}^t\frac{n_s}{s(s-1)}.
\end{equation}
For any \(0\le j<N\), count the survivors in the first \(j\)
packings individually. The rest have depth below \(s\) and belong to
the family from which \(\mathcal P_{j+1}\) was chosen. Their packing
size is at most \(a_{j+1}\), so Lemma~\ref{lem:depth} gives
\begin{equation}\label{eq:prefix}
              n_s\le\sum_{i=1}^j a_i+M_s a_{j+1}.
\end{equation}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.85cm,y=.45cm]
\fill[sea!7] (3.5,0) rectangle (10.55,5.68);
\foreach \x/\y in {1/7.3,2/6.5,3/6,4/5.4,5/5,6/4.5,7/3.8,8/3.6,9/3.25,10/3}{
 \ifnum\x<4 \draw[vertical] (\x-.30,0) rectangle (\x+.30,\y);
 \else \draw[horizontal] (\x-.30,0) rectangle (\x+.30,\y);\fi
}
\draw[ink!70] (.3,0)--(10.7,0);
\draw[densely dashed,ink] (3.5,-.3)--(3.5,7.5);
\draw[densely dotted,sea,thick] (4.31,5.4)--(10.6,5.4);
\foreach \x/\y/\lab in {1/7.3/1,3/6/j,4/5.4/{j+1},10/3/N}
  \node[note,above] at (\x,\y) {\(a_{\lab}\)};
\node[note,text=ochre,below] at (2,-.1) {\(\sum_{i\le j}a_i\)};
\node[note,text=sea,below] at (7,-.1) {At most \(M_s a_{j+1}\) survivors};
\end{tikzpicture}
\caption{The bars give the original packing sizes. After step \(s\)
we bound the number left to the right of the cut by applying the
depth estimate once to the whole suffix. We can choose a different
cut for each \(s\).}
\label{fig:cut}
\end{figure}

The choice of \(j\) in Figure~\ref{fig:cut} matters. In~\eqref{eq:cost} the coefficient
\(M_s/(s(s-1))=4-7/s\) of \(a_{j+1}\) from a single cut can be
almost four. We want every coefficient to be at most one. We therefore
average over four consecutive cuts, using a fresh block of four
indices for each \(s\).

For \(s=2\) use \(j=0\). For \(3\le s\le t\) average
\eqref{eq:prefix} over \(4s-11\le j\le4s-8\), as allowed by
\(N\ge4t-7\). Denote the resulting upper bound in~\eqref{eq:cost}
by \(\sum_i c_i a_i\). Then \(c_1=1\). For
\(4s-10\le i\le4s-7\), the terms indexed by smaller group sizes
vanish, while those indexed by larger sizes together with \(D/t\)
contribute \(1/s\). The four cuts for \(s\) count \(a_i\) once with
coefficient \(M_s\) and at most three times in the prefix. Hence
\[
              c_i\le\frac1s+\frac{M_s+3}{4s(s-1)}\le1 .
\]
All later indices have coefficient \(1/t\). Summing the coefficients
in each of the averaged bounds gives
\begin{align*}
 \sum_i c_i
 &=\frac Nt+\frac12+\sum_{s=3}^t
      \frac{M_s+4s-19/2}{s(s-1)}\\
 &=\frac Nt+4t-\frac{23}4-3H_t+\frac{11}{2t}
 \ \le\ N-C ,
\end{align*}
where the inequality is~\eqref{eq:conditions}. Since \(a_i\ge u\),
the number of points used on the removed packings is at most
\[
           D-\sum_i(1-c_i)a_i
           \ \le\ D-u\sum_i(1-c_i)\ \le\ D-Cu .
\]

It remains to pierce the family left over. We can use the better of
\(Cu\) and \(u(u+1)/2\). For the quadratic bound, take a vertical
line through the leftmost right side of a rectangle. The intervals
cut out on this line can be pierced by at most \(u\) points, by
repeatedly taking the lowest upper endpoint and discarding the
intervals it pierces. The intervals defining these endpoints are
pairwise disjoint. Every rectangle
missing the line is disjoint from the one defining it, so induction
gives the bound.

If \(u\ge2C-1\), then \(N\le u\). For \(2\le u\le2C-1\),
concavity gives \(u(2C+1-u)/2\ge2C-1\ge N\).
In either case the remainder costs at most \((C+1)u-N\) points.
Adding the two costs gives \(D-N+u\le p-q+1\).

Finally, take \(t=1+\lceil\sqrt C/2\rceil\) and
\(N=\lceil(C+4t-9)t/(t-1)\rceil\).
For \(t\ge3\), \(4t-23/4-3H_t+11/(2t)\le4t-9\), so these
parameters satisfy~\eqref{eq:conditions} for large \(C\) and give
\(N=C+4\sqrt C+O(1)\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sharp}]
By~\cite[Theorem~1]{KZ}, we may take
\(C=15{,}468\). With \(t=61\) and \(N=15{,}954\) we have
\(4t-7\le N\le2C-1\), and \(H_{61}>4.696\) gives
\[
  N(1-1/t)-\left(C+4t-\frac{23}4-3H_t+\frac{11}{2t}\right)>0.20 .
\]
Proposition~\ref{prop:tight} now applies with \(N+2=15{,}956\).
\end{proof}
\FloatBarrier

\section{Discussion}\label{sec:discussion}

Is \(9/2\) the right constant? One reason to ask is that the
construction in Section~\ref{sec:lower} comes with a matching upper
bound. The estimate \(9r/(2r+1)<9/2\) for a single stack would
not by itself imply such a bound. The grid could have smaller
packings than we allowed for, or a carefully chosen subfamily could
be harder to pierce relative to its packing size. The next proposition
rules out both possibilities.

\begin{proposition}\label{prop:barrier}
Start with single rectangles and stacks as in Lemma~\ref{lem:tiling}.
Allow separated copies, interchange of the axes, increasing changes
of coordinates, and any number of applications of the grid construction
of Lemma~\ref{lem:grid}, with either input chosen freely from the
families already constructed. Every subfamily \(\F\) of a family
so obtained can be pierced by at most \(\lfloor 9a(\F)/2\rfloor\)
points.
\end{proposition}

\begin{proof}
First consider one stack. The following table gives nine packings,
one per column. In each block take the indicated pair of tiles,
numbering the blocks from the bottom.
\[
\begin{array}{c@{\qquad}ccccccccc}
\toprule
  \text{Block} &1&2&3&4&5&6&7&8&9\\
\midrule
  \text{Odd}  & AD&AI&BG&BG&CF&CF&DH&EH&EI\\
  \text{Even} & BG&AI&AD&BG&CF&CF&EH&DH&EI\\
\bottomrule
\end{array}
\]
Each pair is disjoint, as Figure~\ref{fig:block} shows. To check
consecutive blocks, compare the tiles reaching the top of one block
with those reaching the bottom of the next. For instance, \(AD\)
cannot be repeated because the two copies of \(D\) would meet, but
it can alternate with \(BG\). The only tile of \(BG\) reaching the
bottom is \(B\), which misses \(D\), and neither reaches the top.
The same check applies to the other columns. Each tile occurs in
exactly two of the nine packings.

Keep track of the copies of the original stacks and single rectangles
throughout the construction. Any two intersecting rectangles from
different such copies cross properly. Indeed, at the step when their
copies first come together, different parallel strips are disjoint.
If a row rectangle meets a column rectangle, each spans the full
width of the other's strip with room to spare, by the choice of
\(\varepsilon\) in Lemma~\ref{lem:grid}. Subsequent changes of
coordinates preserve proper crossings.

Now fix an antichain \(\mathcal A\) of \(\F\) in the
order~\eqref{eq:order}. Rectangles of \(\mathcal A\) from different
original copies are disjoint. In each stack restrict the nine packings
to the tiles in \(\mathcal A\), and put each single rectangle of
\(\mathcal A\) in all nine packings. Taking unions column by column
gives nine packings in \(\F\) of total size at least
\(2|\mathcal A|\). Consequently \(2|\mathcal A|\le9a(\F)\).
By Dilworth's theorem~\cite{Dilworth}, \(\F\) can be partitioned
into at most \(\lfloor9a(\F)/2\rfloor\) chains. One point per
chain suffices.
\end{proof}

Thus even the freedom to change the weights, vary the number of
copies from step to step, or discard rectangles does not improve
the coefficient for these building blocks. Conversely, a \emph{single}
family of \(n\) interior-disjoint rectangles with
\(n>(9/2)a(\F)\) would improve the lower bound. Give every rectangle
unit weight and apply Proposition~\ref{thm:transfer}. More generally,
one may look for a weighted family satisfying (I) with
\(W(\F)>(9/2)a(\F)\).

The distinction between the construction and the general problem
is important. An arbitrary antichain need not split into disjoint
copies of our stacks. Moreover, the fractional lower bound need not
capture the full cost of ordinary piercing. On the other hand, a single counterexample
to the proposed upper bound would improve the asymptotic lower bound.
Indeed, if a family with packing size \(a\) requires \(b>(9/2)a\)
points, then \(\lfloor(p-1)/a\rfloor\) separated copies require
\((b/a)p-O(1)\) points and have the \((p,2)\) property for large \(p\). In view of Theorem~\ref{thm:lower}, our question
is equivalently the following.

\medskip
\noindent\textbf{Question.}
Can every family of axis-parallel rectangles with the \((p,2)\)
property be pierced by at most \(\lfloor9(p-1)/2\rfloor\) points?
\FloatBarrier

\paragraph{Use of AI.}
The author used OpenAI's ChatGPT to help develop some of the ideas in
this paper, particularly the construction for the lower bound.
ChatGPT also assisted with some of the technical calculations and,
to a limited extent, with drafting and revising the manuscript.
\FloatBarrier

\end{document}